\documentclass[11pt,twoside,letterpaper]{article}
\usepackage[width=400pt,height=606pt,top=87pt,headheight=15pt,headsep=18pt,
            hcentering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{tikz}
\usepackage[font=small,labelfont=sc,labelsep=period]{caption}
\usepackage{needspace}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Disjoint Euclidean balls whose polynomial hull gains interior},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Polynomial hulls of finite unions of arbitrarily separated closed unit balls},
  pdfkeywords={polynomial convexity, congruent balls, complex tangents, several complex variables}
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}%
 {-3.2ex plus -1ex minus -.2ex}{1.6ex plus .2ex}%
 {\normalfont\large\centering\scshape}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\makeatother
\newcommand{\heading}[1]{\par\Needspace{4\baselineskip}\medskip
  \noindent\textbf{#1.}\enspace\ignorespaces}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ball}{\overline B}
\newcommand{\half}{\tfrac12}
\newcommand{\tang}[1]{\operatorname{tr}_{H_{#1}}}
\newcommand{\ip}[2]{\langle #1,#2\rangle_{\R}}
\newcommand{\hor}{\Delta_{\!H}}
\DeclareMathOperator{\dist}{dist}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}

\title{\vspace{-2.2em}\LARGE Disjoint Euclidean balls whose\\[2pt]
       polynomial hull gains interior}
\author{Peiwei Wu and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 26, 2026}

\begin{document}
\maketitle
\vspace{-1.05em}

\begin{abstract}
For every \(n\ge2\) and \(\Lambda>0\), we construct a finite union
of disjoint closed Euclidean unit balls in \(\C^n\) with pairwise
center distances greater than \(\Lambda\) whose polynomial hull
contains a closed ball of radius \(1/2\) disjoint from the union.
This disproves the finite-ball conjecture attributed to Bishop.
One list of centers in \(\C^2\) works in every dimension by
adjoining zeros. If the list may depend on \(n\), then for each
\(\varepsilon>0\) and all sufficiently large \(D\) we can place
the centers on the sphere of radius \(D\) so that the hull contains
the concentric ball of radius \(D+1-\varepsilon\).
A sheared lattice locates small boundary patches on which every
polynomial attains its maximum modulus over a deformed ball.
Lattice translations separate the patches across charts.
\end{abstract}

\section{The finite-ball question}\label{sec:intro}

Kallin \cite{K} proved that the union of three pairwise disjoint closed
Euclidean balls in \(\C^n\) is polynomially convex. She also exhibited
three disjoint closed polydiscs for which the conclusion fails. Does the
roundness of the balls suffice for an arbitrary finite family?
Vitushkin \cite[p.~213]{V} records the affirmative conjecture as
Bishop's. We give counterexamples in every complex dimension greater
than one.

Write \(\ball_n(c,r)=\{z\in\C^n:|z-c|\le r\}\), with the Euclidean
norm. The polynomial hull of a compact set \(K\subset\C^n\) is
\[
 \widehat K=\{z\in\C^n: |p(z)|\le\max_K |p|
                   \text{ for every }p\in\C[z_1,\ldots,z_n]\}.
\]
Polynomial convexity means \(\widehat K=K\). See Stout \cite{S} for
background.

\begin{theorem}\label{thm:main}
For each \(n\ge2\) there is a finite union
\(K=\bigcup_{i=1}^N\ball_n(c_i,r_i)\) of closed Euclidean balls
of positive radii, with \(|c_i-c_j|>r_i+r_j\) whenever \(i\ne j\),
such that
\[
 \dist(0,K)>\half,\qquad \ball_n(0,\half)\subset\widehat K .
\]
\end{theorem}

Since \(0\in\widehat K\setminus K\), this answers Bishop's question
in the negative. Theorem~\ref{thm:main} allows the radii to differ.

\heading{Unit balls at arbitrary separation}
In fact, given any \(\Lambda>0\), we can take \(r_i=1\) for all \(i\)
and require
\[
 |c_i-c_j|>\max\{\Lambda,2\}\quad(i\ne j),\qquad
 \ball_n(0,\half)\subset\widehat K\setminus K .
\]
Theorem~\ref{thm:separated} gives two choices of centers in
\(\C^2\times\{0\}\). They can have a common norm, or all their real
coordinates can be multiples of \(1/8\). Theorem~\ref{thm:explicit}
gives explicit scales for both choices. The number of balls
must grow with \(\Lambda\). The argument in Section~\ref{sec:unit}
gives \(N>1+\Lambda^2/4\).

\heading{The size of the hull}
If the centers have norm \(D\), the hull lies in \(\ball_n(0,D+1)\).
Confining the centers to a complex two-plane also confines the hull
to its closed unit neighborhood. Section~\ref{sec:filling} removes this
restriction by distributing the centers over parallel slices. For
fixed \(n,\Lambda\) the resulting hull contains
\(\ball_n(0,D+1-\varepsilon)\) for every sufficiently large \(D\)
depending on \(\varepsilon>0\). In particular, the open ball of
radius \(D-1\) lies entirely in the hull difference when
\(0<\varepsilon<1\).

The least number of balls is a separate question
\cite[\S 2]{L}. In subsequent work \cite{WP} we prove polynomial
convexity for four congruent balls and give an eight-ball
counterexample. Neither construction here settles the four-ball
case with unrestricted radii.

In one complex variable a finite union of pairwise disjoint closed
discs has connected complement and is therefore polynomially convex.
Thus the phenomenon begins in complex dimension two.

\heading{The role of the geometry}
Congruence alone permits quite different behavior for other convex
bodies. Backlund and F\"allstr\"om \cite[Theorem~2.1]{BF} give three
disjoint congruent copies of
\(\{|z_1|^2+|z_2|^2+|z_3|^{2m}\le1\}\) in \(\C^3\) whose union has
nontrivial hull, for a suitable integer \(m\). Kallin's theorem rules
out \(m=1\) for such a triple.

A finite union of pairwise disjoint closed balls is polynomially
convex if all centers lie in the standard real subspace
\(\R^n\subset\C^n\). By unitary invariance the same holds
for a Lagrangian plane \(V\), that is, a real \(n\)-plane with
\(iV=V^\perp\). Gorai \cite[Result~1.2]{G} recalls the real
case. The more general assertion in \cite[Theorem~1.4]{G} concerns
centers in \(\bigcup_{0\le\theta\le\pi/2}e^{i\theta}V\).
Translating a center to the origin need not preserve this condition,
even after a change of unitary frame \cite[\S 3]{WP}. We do not
use the assertion.

A large hull is possible even for a totally disconnected set.
J\"oricke \cite[Remark~3 and the main theorem]{J} constructed a Cantor set on the unit sphere in \(\C^2\)
whose hull contains a prescribed smaller concentric ball.
For related questions about hulls of arcs and curves see Izzo and
Stout \cite{IS}. A Cantor set admits finite partitions into disjoint
compact sets of arbitrarily small diameter. Passing from each piece
to a round ball containing it can destroy disjointness. Even when one
can bound the size of a group of pieces that must be covered together,
the radii of the resulting balls may depend on the group.

There is also an obstruction to finding the extra hull points by
spanning a surface. Nemirovski \cite{N} proved that every finite union
\(K\) of pairwise disjoint closed balls is rationally convex. Thus
for each \(a\notin K\) some polynomial \(q\) vanishes at \(a\) and has
no zero on \(K\). Let a map from a connected compact Riemann surface
with nonempty boundary be continuous, holomorphic on the interior,
and send the boundary into \(K\). Each boundary component maps into a single ball.
The composition with \(q\) therefore has winding number zero on each
component, since the ball is contractible. The argument principle
excludes \(a\) from the image of the interior.

\heading{Idea of the proof}
Let \(X=\{\rho\le0\}\) be a small deformation of the closed unit
ball in \(\C^2\). We seek a set of boundary points on which every
polynomial attains its maximum modulus over \(X\). To find such a
set, maximize \(|p(z)|^2+\epsilon|z|^2\) for \(\epsilon>0\).
A boundary point at which the real Hessian of \(\rho\) has negative
trace on the complex tangent line cannot be a maximum. It will
suffice to cover the remaining boundary points and let \(\epsilon\)
decrease to zero.

In a tangent frame write \(x,y\) for the coordinates along the complex
line and \(t\) for the third real tangent coordinate. We want a periodic
function \(\Phi\) whose horizontal Laplacian is positive off small
patches. There is a constraint at \emph{every} height \(t\). The
integral of the Laplacian over a horizontal period must vanish.
A function of \(x,y\) alone would leave entire lines of exceptions in the
\(t\)-direction. We shear a three-dimensional lattice so that the
exceptional patches lie near isolated points in three dimensions
and the integral constraint holds exactly.

To obtain \(\rho\) we subtract a sum of localized copies of
\(s^2\Phi(\,\cdot\,/s)\) from \(|z|^2-1\) in small charts.
The factor \(s^2\) leaves the second derivatives at their original scale while making the displacement and the change
of normal small. The patches within each chart have diameter much
less than their separation. Different charts need not agree.

There are two ways to handle an overlap. In
Sections~\ref{sec:cover} and~\ref{sec:slices} we merge intersecting
balls, using separation within each chart to bound the number of
initial balls in any final ball. This gives the specific family of
Proposition~\ref{prop:slices} and Corollary~\ref{cor:dilation}.
Mergers add radii, and a common dilation preserves their ratios.

For unit balls we change the construction at the level of the
potential. Section~\ref{sec:unit} exhibits
two distinct centers that nearly coincide in adjacent charts. We
move the exceptional patches themselves by choosing the phases of
the periodic potentials before forming the sum. A determinant
identity separates the constant translation between two frames from
its variation across a chart. This makes it possible to keep every
initial ball at the same radius. The argument uses the maximum test
and the potential of Sections~\ref{sec:test}--\ref{sec:perturb}
without any merging.

The same comparison permits successive phase choices in nearby
slices of different radii. This is the last step in
Section~\ref{sec:filling}. Section~\ref{sec:formal} describes the
Lean~4 proofs of the twelve numbered results.

\section{A boundary maximum test}\label{sec:test}

Use the real Euclidean structure of \(\C^2\) and put \(Jz=iz\).
For a real unit vector \(v\) let \(H_v=\{v,Jv\}^{\perp}\).
This is a complex line. For a real symmetric form \(A\), set
\[
 \tang{v} A=A[e,e]+A[Je,Je]\qquad(e\in H_v,\ |e|=1).
\]
All derivatives below are real unless a complex differential is
specified. Norms of bilinear forms are operator norms.

\begin{lemma}\label{lem:max}
Let \(X=\{\rho\le 0\}\subset\C^2\) be nonempty and compact, with
\(\rho\) of class \(C^2\) and \(\nabla\rho\ne 0\) on \(\{\rho=0\}\).
Put \(\nu=\nabla\rho/|\nabla\rho|\) there. If a compact set \(K\)
contains every point of \(\partial X\) at which
\(\tang{\nu} D^2\rho\ge 0\), then \(X\subset\widehat K\).
\end{lemma}

\begin{proof}
By regularity, the zero set is the boundary of \(X\).
For a polynomial \(p\) and \(\epsilon>0\) maximize
\(u(z)=|p(z)|^2+\epsilon|z|^2\) on \(X\). For every real unit vector
\(e\), restriction to \(z+\zeta e\), \(\zeta\in\C\), gives
\begin{equation}\label{eq:strict}
 D^2u[e,e]+D^2u[Je,Je]
       =4\bigl(|dp_z(e)|^2+\epsilon\bigr)>0 .
\end{equation}
Indeed, the quadratic term of \(p(z+\zeta e)\) contributes opposite
terms to the two second derivatives of \(|p|^2\).
Consequently a maximum must lie on the boundary.

At such a maximum the tangential derivatives vanish, so
\(\nabla u=\lambda\nabla\rho\). The derivative in the inward direction
\(-\nu\) is nonpositive, giving \(\lambda\ge0\).
For any tangent vector \(\xi\), choose a \(C^2\) curve \(\gamma\)
in the regular level set with this initial velocity at the maximum.
Differentiating \(\rho\circ\gamma=0\) twice gives
\[
 0\ge (u\circ\gamma)''(0)
   =D^2u[\xi,\xi]-\lambda D^2\rho[\xi,\xi].
\]
Adding for \(e,Je\in H_\nu\) and using \eqref{eq:strict} yields
\(0<\tang{\nu}D^2u\le\lambda\tang{\nu}D^2\rho\).
In particular the trace of \(D^2\rho\) there is strictly positive
on \(H_\nu\). Thus \(K\) contains a maximizer, and for \(x\in X\)
\[
 |p(x)|^2\le\max_K |p|^2+\epsilon\max_{z\in K}|z|^2 .
\]
Letting \(\epsilon\) tend to zero proves the assertion.
\end{proof}

The covering set \(K\) may extend outside \(X\). This freedom lets
us place the centers of the initial balls on the unperturbed sphere.

\section{A periodic potential with isolated exceptions}\label{sec:periodic}

For \(u=(x,y,t)\in\R^3\) write \(\hor=\partial_x^2+\partial_y^2\).
We first build a nonnegative periodic function \(F\) of horizontal
mean one at each height. We can then solve \(\hor\Phi=1-F\) by
a finite Fourier sum. Fix
\begin{equation}\label{eq:fourier}
 \tau=2^{-26},\qquad d=2^{60},\qquad L=2d,\qquad B=2^{448}.
\end{equation}
The Fourier cutoff \(d\) is smaller than \(L\). This will exclude
all nonconstant modes with zero horizontal frequency.

\begin{lemma}\label{lem:periodic}
The lattice
\[
 Q=\{(k,\ell,j+k/L):k,\ell,j\in\Z\}
\]
has minimum separation one. There is a real \(Q\)-periodic
trigonometric polynomial \(\Phi\) with
\begin{align}
 \max\{|\Phi|,|D\Phi|,\|D^2\Phi\|\}&\le B ,
       \label{eq:multipliers}\\
 \hor\Phi(u)&\ge\half
       \quad\text{if }\dist(u,Q)>3\tau . \label{eq:positive}
\end{align}
\end{lemma}

\begin{proof}
The first two coordinates of a lattice difference are integers.
If both vanish, the last coordinate is an integer as well. This
proves the separation assertion, with equality on a vertical pair.

Take the one-periodic function of mean one
\[
 g(v)=\frac{4^d}{\binom{2d}{d}}\cos^{2d}(\pi v)
     =\sum_{a=-d}^{d} c_a e^{2\pi iav},
 \qquad c_a=\frac{\binom{2d}{d+a}}{\binom{2d}{d}} .
\]
The expansion follows from the binomial theorem. In particular
\(0<c_a\le c_0=1\), \(c_{-a}=c_a\), and \(g(0)\le2d+1\).
The product \(g(x)g(y)g(t)\) is concentrated near \(\Z^3\), but its
horizontal mean is \(g(t)\). For example, at \(t=1/2\) it vanishes
identically. We use the shear in Figure~\ref{fig:shear} and set
\begin{equation}\label{eq:shear}
 F(x,y,t)=g(x)g(y)g(t-x/L).
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.62cm,y=1.48cm,font=\footnotesize]
 \foreach \shift in {0,10.7}{
  \begin{scope}[xshift=\shift*0.62cm]
   \draw[black!50,thin] (0,0) rectangle (8,1);
   \draw[densely dashed,black!60] (0,0.5)--(8,0.5);
   \node[left] at (0,1) {\(1\)};
   \node[left] at (0,.5) {\(\tfrac12\)};
   \node[left] at (0,0) {\(0\)};
   \node[below] at (0,-.02) {\(0\)};
   \node[below] at (8,-.02) {\(L\)};
   \node[above] at (0,1.02) {\(t\)};
   \node[right] at (8.06,0) {\(x\)};
  \end{scope}
 }
 \foreach \k in {0,...,8}{
  \fill (\k,0) circle (1.65pt);
  \fill (\k,1) circle (1.65pt);
  \fill ({10.7+\k},{\k/8}) circle (1.65pt);
 }
 \fill (10.7,1) circle (1.65pt);
 \fill (18.7,0) circle (1.65pt);
 \node at (4,1.22) {\(\Z^3\)};
 \node at (14.7,1.22) {\(Q\)};
\end{tikzpicture}
\caption{Lattice points in the plane \(y=0\), drawn with \(L=8\).
The shear places successive columns at different heights modulo one.
The dashed lines mark \(t=1/2\).}\label{fig:shear}
\end{figure}

The transformation \((x,y,t)\mapsto(x,y,t-x/L)\) sends \(Q\)
onto \(\Z^3\). In the expansion of \eqref{eq:shear}, each triple
\((a,b,c)\in\{-d,\ldots,d\}^3\) has frequency
\(\xi=(a-c/L,b,c)\). Its horizontal part \(\xi_H\) satisfies
\begin{equation}\label{eq:gap}
 L^2|\xi_H|^2=(La-c)^2+(Lb)^2 .
\end{equation}
The right side is an integer. If it vanishes, then \(b=0\) and
\(La=c\), whence \(a=c=0\) because \(|c|\le d<L\).
Horizontal averaging over \([0,L]\times[0,1]\) thus leaves just
the constant coefficient \(c_0^3=1\), for every fixed \(t\).

For nonzero triples, \eqref{eq:gap} gives
\(|\xi_H|^2\ge L^{-2}\). Define
\[
 \Phi(u)=
 \sum_{\substack{|a|,|b|,|c|\le d\\(a,b,c)\ne(0,0,0)}}
 \frac{c_a c_b c_c}{4\pi^2|\xi_H|^2}
 e^{2\pi i\,\xi\cdot u}.
\]
Opposite triples give conjugate terms. The sum is real and
\(Q\)-periodic, and applying \(\hor\) gives precisely \(1-F\).
Since \(|\xi|\le4d\), the derivative of order \(j=0,1,2\) of each
summand has norm at most \((2\pi)^{j-2}L^2(4d)^j\).
For \(j=2\) this uses \(\|\xi\xi^{T}\|=|\xi|^2\). Thus all three
norms in \eqref{eq:multipliers} are bounded by
\[
 (2d+1)^3 L^2(4d)^2<2^{432}<B .
\]

It remains to localize the set where \(F\) can exceed \(1/2\).
If \(x,y,t-x/L\) are within \(\tau\) of integers \(k,\ell,j\),
respectively, then
\[
 |u-(k,\ell,j+k/L)|^2
 \le \bigl(2+(1+1/L)^2\bigr)\tau^2 < (3\tau)^2 .
\]
Hence for \(\dist(u,Q)>3\tau\) at least one of the three arguments
of \(g\) has distance \(r>\tau\) from \(\Z\). Since
\(\sin(\pi r)\ge 2r\) on \([0,1/2]\), the corresponding squared
cosine is at most \(1-4\tau^2\).

Set \(m=(4\tau^2)^{-1}=2^{50}\), so \(d=1024m\).
Bernoulli's inequality gives
\((1-1/m)^m\le(1+1/m)^{-m}\le1/2\). Consequently
\[
 0\le F(u)\le(2d+1)^3(1-4\tau^2)^d
      \le (2d+1)^3\,2^{-1024}<\half .
\]
This proves \eqref{eq:positive}.
\end{proof}

\section{Perturbing the sphere}\label{sec:perturb}

We use two length scales. On a chart of size \(\delta\) we keep
the tangent frame fixed. Within that chart the lattice spacing is
\(s\). Small \(\delta B\) controls the error in the frame, and
small \(s/\delta\) controls the terms from differentiating the
cutoffs. We take
\begin{equation}\label{eq:scales}
 \delta=2^{-480},\qquad s=2^{-1024},\qquad
 M=2^{20},\qquad A_0=64 .
\end{equation}
Here \(M\) bounds two local counts, one for the cutoffs and one for
the merging of balls. The amplitude \(A_0\) is chosen to overcome
the tangential trace \(4\) of \(|z|^2\).

\heading{The charts}
Use the finite set of indices
\[
 W=\{w\in\delta\Z^4:\bigl||w|-1\bigr|\le2\delta\}.
\]
For \(w\in W\) put \(a=a_w=w/|w|\) and, in complex coordinates, set
\(e=e_w=(-\overline{a_2},\overline{a_1})\). The vectors
\(e,Je,Ja,a\) are real orthonormal, since \(e\) is Hermitian
orthogonal to \(a\) and has norm one. Write
\[
 P_wz=\bigl(\ip{z}{e},\ip{z}{Je},\ip{z}{Ja}\bigr).
\]
Thus \(P_w^*P_w\) is the real orthogonal projection onto \(a^\perp\).
The first two coordinates of \(P_w\) identify \(H_a\) with the
horizontal plane of Lemma~\ref{lem:periodic}.

With \(b_+=\max\{b,0\}\) define
\[
 \chi_w(z)=\left(1-\frac{|z-w|^2}{16\delta^2}\right)_+^3 .
\]
These \(C^2\) cutoffs vanish outside \(|z-w|\le4\delta\) and satisfy
\begin{equation}\label{eq:cutoff}
 0\le\chi_w\le1,\qquad |D\chi_w|\le2/\delta,\qquad
 \|D^2\chi_w\|\le2/\delta^2 .
\end{equation}
Indeed, for \(b=1-|v|^2>0\) the gradient and Hessian of \(b^3\)
are \(-6b^2v\) and \(-6b^2I+24b\,vv^T\). Both tend to zero at
\(|v|=1\). Their norms are at most \(6\) and \(30\), respectively,
before scaling by \(4\delta\).

At any \(z\) at most \(9^4<M\) indices satisfy \(|z-w|\le4\delta\),
by counting the possible multiples of \(\delta\) in each coordinate.
If \(\bigl||z|-1\bigr|\le\delta\), rounding each coordinate of \(z\)
to a nearest multiple of \(\delta\) gives \(|z-w|\le\delta\), hence
\(w\in W\). This index alone gives
\begin{equation}\label{eq:sum}
 \sum_{w\in W}\chi_w(z)\ge(15/16)^3>27/64
       \qquad\text{when }\bigl||z|-1\bigr|\le\delta .
\end{equation}

\heading{The defining function}
Put
\[
 \begin{aligned}
 h(z)&=A_0s^2\sum_{w\in W}\chi_w(z)\Phi(P_wz/s),\\
 \rho(z)&=|z|^2-1-h(z),\qquad X=\{z\in\C^2:\rho(z)\le0\}.
 \end{aligned}
\]
Call \(w\) active at \(z\) if \(\chi_w(z)>0\). The only part of the
level set we shall need to cover is
\begin{equation}\label{eq:patches}
 \Sigma=\{z:\rho(z)=0,\ \dist(P_wz/s,Q)\le3\tau
                    \text{ for some active }w\}.
\end{equation}

\begin{proposition}\label{prop:boundary}
The set \(X\) is compact and contains \(\ball_2(0,\half)\).
Its boundary is the regular level set \(\{\rho=0\}\), and
\(\tang{\nu}D^2\rho<0\) on \(\partial X\setminus\Sigma\).
In particular \(X\subset\widehat K\) for every compact
\(K\subset\C^2\) containing \(\Sigma\).
\end{proposition}

\begin{proof}
Let \(U=A_0MB=2^{474}\). By \eqref{eq:multipliers} and
\eqref{eq:cutoff}, counting the cutoffs at each point gives
\begin{equation}\label{eq:first}
 |h|\le Us^2\le\tau s,\qquad
 |Dh|\le U(s+2s^2/\delta)\le\delta .
\end{equation}
For the Hessian, separate the terms with both derivatives on the
oscillation. With \(u_w=P_wz/s\) write
\begin{equation}\label{eq:hessian}
 D^2h=A_0\sum_w\chi_w A_w+E,\qquad
 A_w=P_w^*D^2\Phi(u_w)P_w,\quad \|A_w\|\le B .
\end{equation}
Since \(P_w\) is fixed within each summand, setting
\(G_w=P_w^*\nabla\Phi(u_w)\) gives
\[
 E=A_0\sum_w\bigl[
 s(\nabla\chi_w\otimes G_w+G_w\otimes\nabla\chi_w)
       +s^2\Phi(u_w)D^2\chi_w\bigr] .
\]
In particular
\begin{equation}\label{eq:error}
 \|E\|\le U(4s/\delta+2s^2/\delta^2)<1 ,
\end{equation}
since \(s/\delta=2^{-544}\). This accounts for both mixed terms.

By \eqref{eq:first}, \(X\) is closed and bounded, and \(\rho<0\)
on \(\ball_2(0,\half)\). At a zero of \(\rho\),
\begin{equation}\label{eq:height}
 \bigl||z|-1\bigr|\le\bigl||z|^2-1\bigr|=|h(z)|\le\tau s<\delta .
\end{equation}
Throughout the shell \(\bigl||z|-1\bigr|\le\delta\) the outward
radial derivative is bounded below by \(2-3\delta>0\).
Thus the zero level is regular and each ray from the origin meets
it exactly once.

To compare the tangent planes, put \(v=z-\nabla h/2\) at a boundary
point. The outward unit normal is \(\nu=v/|v|\), so
\[
 |\nu-z|\le\bigl||v|-1\bigr|+\half|Dh|
          \le\bigl||z|-1\bigr|+|Dh|\le2\delta .
\]
For every active \(w\) at this point we have
\begin{equation}\label{eq:frame}
 |z-a_w|\le |z-w|+|w-a_w|\le6\delta,\qquad
 |\nu-a_w|\le8\delta .
\end{equation}

Now fix \(z\in\partial X\setminus\Sigma\). For each active \(w\),
the definition of \(P_w\) and \eqref{eq:positive} give
\[
 \tang{a_w} A_w=\hor\Phi(u_w)\ge\half .
\]
For unit vectors \(v,v'\) and a symmetric form \(A\) we have
\[
 |\tang{v}A-\tang{v'}A|\le4\|A\|\,|v-v'|.
\]
Indeed, subtract \(A[v,v]+A[Jv,Jv]\) from the full trace to obtain
\(\tang{v}A\). The first of these terms changes by
\(A[v-v',v+v']\), and the second has the same bound. By
\eqref{eq:frame}, in each active chart we obtain
\[
 \tang{\nu} A_w\ge \half-32\delta B=\half-2^{-27}>0 .
\]
We may therefore use the lower bound \eqref{eq:sum} on the sum of
the nonnegative weights. Since the real dimension of \(H_\nu\) is
two, \eqref{eq:hessian} and \eqref{eq:error} yield
\begin{equation}\label{eq:trace}
 \begin{aligned}
 \tang{\nu} D^2\rho
 &\le 4-A_0\sum_w\chi_w(\half-32\delta B)+2\|E\|\\
 &\le 4-27(\half-2^{-27})+2
       =-\frac{15}{2}+\frac{27}{2^{27}}<0 .
 \end{aligned}
\end{equation}
The last assertion follows from Lemma~\ref{lem:max}.
\end{proof}

\section{A disjoint cover of the exceptional patches}\label{sec:cover}

The points of \(\Sigma\) are specified in three projected coordinates.
We first recover the fourth coordinate to accuracy \(2\tau s\).
We then replace the resulting cover by disjoint balls. The difficulty
in the second step is that replacing two intersecting balls by one
larger ball can create new intersections.

\heading{Lifting the lattice points}
For every \(w\in W\) and \(q\in Q\) with \(|sq|\le7\delta\) take the
closed ball of radius \(R=8\tau s\) about
\begin{equation}\label{eq:center}
 b_{w,q}=P_w^*(sq)+\sqrt{1-|sq|^2}\,a_w .
\end{equation}
This gives a finite indexed family, since \(W\) is finite and \(Q\)
is discrete and closed. Each center has norm one, with \(P_w b_{w,q}=sq\).
Consequently two different indices in the same chart have centers
at distance at least \(s\). Centers from different charts may coincide.

Since \(1-\sqrt{1-u}\le u\) for \(0\le u\le1\), the centers satisfy
\begin{equation}\label{eq:near}
 |b_{w,q}-a_w|\le7\delta+49\delta^2\le8\delta,\qquad
 |b_{w,q}-w|\le10\delta .
\end{equation}

\begin{lemma}\label{lem:cover}
Every \(z\in\Sigma\) satisfies \(|z-b_{w,q}|<5\tau s\) for some
index \((w,q)\) of the family.
\end{lemma}

\begin{proof}
Choose an active \(w\) and a nearest \(q\in Q\) as in
\eqref{eq:patches}, so \(|P_wz-sq|\le3\tau s\). By
\eqref{eq:frame}, \(|P_wz|\le|z-a_w|\le6\delta\). Thus
\(|sq|\le6\delta+3\tau s\le7\delta\), as required in
\eqref{eq:center}.

Write \(\alpha=\ip{z}{a_w}\) and \(\beta=\sqrt{1-|sq|^2}\).
The estimate \(|z-a_w|\le6\delta\) gives \(\alpha\ge1-6\delta\),
and \(\beta\ge1-49\delta^2\). In particular \(\alpha+\beta>1\).
For the missing coordinate, the height bound \eqref{eq:height} gives
\begin{align*}
 |\alpha-\beta|
 &=\frac{\bigl||z|^2-1-|P_wz|^2+|sq|^2\bigr|}{\alpha+\beta}\\
 &\le \bigl||z|^2-1\bigr|+(|P_wz|+|sq|)\,|P_wz-sq|\\
 &\le (1+39\delta)\tau s<2\tau s .
\end{align*}
Hence \(|z-b_{w,q}|\le|P_wz-sq|+|\alpha-\beta|<5\tau s\).
\end{proof}

\heading{Merging intersecting balls}
Whenever two current closed balls intersect, including a tangency,
replace them by the closed ball of center \(b\) and radius \(r\) given by
\begin{equation}\label{eq:merge}
 b=\frac{r_1 b_1+r_2 b_2}{r_1+r_2},\qquad r=r_1+r_2 ,
\end{equation}
where \(b_i,r_i\) are their centers and radii. The displacement
from \(b_1\) is \(r_2|b_1-b_2|/(r_1+r_2)\le r_2\), and similarly
for \(b_2\). Thus
\begin{equation}\label{eq:containment}
 |b-b_1|+r_1\le r,\qquad |b-b_2|+r_2\le r .
\end{equation}
The new ball contains both old balls in full. The number of balls
drops at each step, so the procedure ends with pairwise disjoint
closed balls.

Assign to each initial ball its index \((w,q)\), keeping distinct
indices even at a repeated center. A replacement takes the union
of the two sets of indices. At every stage these sets partition
the initial indices, and a ball assigned \(m\) indices has radius
\(mR\). It contains all \(m\) corresponding initial centers.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:merge}
At every stage each ball is assigned at most \(M\) indices,
regardless of the order of the replacements.
\end{lemma}

\begin{proof}
Consider the first replacement that would produce a ball with
more than \(M\) indices. Its two predecessors have at most \(M\)
indices each. Thus the newly formed ball has diameter at most
\begin{equation}\label{eq:diameter}
 4MR=32M\tau s=s/2<s .
\end{equation}
No two of its assigned indices can come from one chart, by the
separation of the projected lattice points.

Fix one of the assigned initial centers \(b_0\). For every other
assigned center \(b_{w,q}\), and also for \(b_0\) itself,
\eqref{eq:near} gives
\[
 |w-b_0|\le|w-b_{w,q}|+|b_{w,q}-b_0|
       \le10\delta+s/2\le11\delta .
\]
Each coordinate of \(w\) belongs to an interval of length
\(22\delta\), containing at most \(23\) multiples of \(\delta\).
There are at most \(23^4=279841<M\) such charts. As each contributes
at most one index, this contradicts the choice of the replacement.
\end{proof}

\heading{The union in two dimensions}
Write \(K_2\) for the final union. By Lemma~\ref{lem:merge},
each final radius is at most \(MR=s/8\). Each ball contains a point
of the unit sphere and has diameter at most \(s/4\), so
\[
 \dist(0,K_2)\ge1-s/4>\half .
\]
Lemma~\ref{lem:cover} and \eqref{eq:containment} imply
\(\Sigma\subset K_2\). Proposition~\ref{prop:boundary} now gives
\begin{equation}\label{eq:two}
 \ball_2(0,\half)\subset X\subset\widehat{K_2} .
\end{equation}
This proves Theorem~\ref{thm:main} in \(\C^2\).

\section{The additional coordinates}\label{sec:slices}

Let \(n>2\). Append \(n-2\) zero complex coordinates to every
final center and use the same radii for closed Euclidean balls in
\(\C^n\). Denote their union by \(K_n\). The distances between centers
and the distances of centers from the origin are unchanged, so
strict separation persists and \(\dist(0,K_n)\ge1-s/4\).
The margin in Lemma~\ref{lem:cover} supplies a lower bound on the
thickness of the hull in the additional coordinates. The two length
scales in the next estimate are \(\tau s=2^{-1050}\) and
\(s/8=2^{-1027}\).

\begin{proposition}\label{prop:slices}
Writing \(\C^n=\C^2\times\C^{n-2}\) with coordinates \((z,y)\),
we have
\begin{equation}\label{eq:product}
 \ball_2(0,\half)\times\ball_{n-2}(0,\tau s)
       \subset\widehat{K_n}\subset\{(z,y):|y|\le s/8\}.
\end{equation}
\end{proposition}

\begin{proof}
Fix \(y\) with \(|y|\le\tau s\). For every \(z\in\Sigma\),
Lemma~\ref{lem:cover} gives an index \((w,q)\) with
\[
 |(z,y)-(b_{w,q},0)|\le|z-b_{w,q}|+|y|<6\tau s<R .
\]
The entire initial \(n\)-dimensional ball about \((b_{w,q},0)\)
is contained in its final ball. Indeed, the displacement inequalities
\eqref{eq:containment} hold at every step after appending the zero
coordinates. Hence the compact slice
\(K_n(y)=\{z:(z,y)\in K_n\}\) contains \(\Sigma\).

Apply Proposition~\ref{prop:boundary} to this slice. For every
polynomial \(p\) in \(n\) variables, \(p(\,\cdot\,,y)\) is a polynomial
in two variables, so for every \(x\in X\)
\[
 |p(x,y)|\le\max_{z\in K_n(y)}|p(z,y)|\le\max_{K_n}|p|.
\]
This proves the first inclusion. For the second, every unit
\(v\in\C^{n-2}\) defines a polynomial
\(p_v(z,y)=\sum_j\overline{v_j}y_j\). Its modulus is at most \(s/8\)
on \(K_n\) by the radius bound, hence also on \(\widehat{K_n}\).
Taking the supremum over \(v\) gives \(|y|\le s/8\).
\end{proof}

In particular, \(p(z,y)=y_1\) separates the point with \(z=0\) and
\(y=(1/4,0,\ldots,0)\) from \(K_n\). The unscaled union therefore
cannot give the radius in Theorem~\ref{thm:main} when \(n>2\).

\Needspace{16\baselineskip}
\begin{corollary}[Dilation]\label{cor:dilation}
For \(n>2\), the hull of this particular union lies in the slab
\(\{|y|\le s/8\}\), by testing linear functionals of the last \(n-2\)
coordinates. Since it contains the closed ball of radius \(\tau s\)
about the origin, dilating all centers and radii by \(1/(2\tau s)\)
gives a union disjoint from the closed half-ball whose polynomial
hull contains that half-ball.
\end{corollary}

\begin{proof}
By \eqref{eq:two} and \eqref{eq:product},
\(\ball_n(0,\tau s)\subset\widehat{K_n}\) for every \(n\ge2\).
Substitution \(p\mapsto p(D\,\cdot)\) is invertible on polynomials.
Thus, in every such dimension,
\[
 \begin{gathered}
 D=\frac{1}{2\tau s}=2^{1049},\qquad \widehat{D K_n}=D\widehat{K_n},\\[2pt]
 \ball_n(0,\half)=D\ball_n(0,\tau s)\subset\widehat{D K_n},\\[2pt]
 \dist(0,D K_n)=D\dist(0,K_n)\ge D(1-s/4)>\half .
 \end{gathered}
\]
All pairwise gaps are multiplied by \(D\). This completes the proof
of Theorem~\ref{thm:main}.
\end{proof}

\heading{Specifying the family}
The centers and radii can be specified without evaluating \(\Phi\)
or locating any point of \(\Sigma\). Form the list of pairs
\((w,q)\in W\times Q\) with \(|sq|\le7\delta\), use
\eqref{eq:center}, then apply \eqref{eq:merge}. For a deterministic
choice, order the initial indices lexicographically by
\((w/\delta,k,\ell,j)\), keep each set of assigned indices sorted,
and always merge the first intersecting pair in lexicographic order.
The real coordinates of the centers are algebraic, since the frames
and lifts use only arithmetic operations and positive square roots
starting from rational data. The radii are rational. Comparison of
squared distances with squared sums of radii therefore decides every
intersection, including equality.

\section{Unit balls and the choice of scale}\label{sec:unit}

For a finite list \(c=(c_i)\) in \(\C^2\) let
\[
 K_n(c)=\bigcup_i\ball_n((c_i,0),1),\qquad n\ge2 .
\]
We omit the zero coordinates, and any factor indexed by \(n-2\),
when \(n=2\). We use the real coordinate order
\((\Re z_1,\Im z_1,\Re z_2,\Im z_2)\) on \(\C^2\).

\begin{theorem}[Arbitrary separation]\label{thm:separated}
For every \(\Lambda>0\) there is a nonempty finite list \(c\) such that
\[
 |c_i-c_j|>\max\{\Lambda,2\}\quad(i\ne j),\qquad
 \ball_n(0,\half)\subset\widehat{K_n(c)}\setminus K_n(c)
 \quad(n\ge2).
\]
One may require that all \(c_i\) lie on a single sphere centered at
the origin. Alternatively, one may require \(c_i\in(\tfrac18\Z)^4\).
\end{theorem}

The sphere and the number of centers may vary with \(\Lambda\).
To prescribe a multiple of the sum of two radii as the separation,
take \(\Lambda\) twice that multiple. To prescribe a gap between
the balls, add two to the required gap.

\begin{theorem}[Explicit unit balls]\label{thm:explicit}
There are two finite lists with the same explicit index set.
In the first, \(|c_i|=2^{1559}\). In the second,
\(c_i\in(\tfrac18\Z)^4\) and \(\bigl||c_i|-2^{1559}\bigr|<1/4\).
For either list,
\(|c_i-c_j|>128\) whenever \(i\ne j\), and for every \(n\ge2\),
\begin{equation}\label{eq:unitproduct}
 \ball_2(0,2^{1558})\times\ball_{n-2}(0,\half)
       \subset \widehat{K_n(c)}\setminus K_n(c).
\end{equation}
For the spherical list \(\dist(0,K_n(c))=2^{1559}-1\).
\end{theorem}

The product in \eqref{eq:unitproduct} contains a full
\(n\)-dimensional complex ball of radius \(1/2\). For \(n>2\)
the distinction between the two radii matters. The linear tests
of Proposition~\ref{prop:slices} give \(|y|\le1\) throughout
\(\widehat{K_n(c)}\).

\heading{Why the number of balls must vary}
Suppose the union of \(N\) disjoint unit balls fails to be
polynomially convex. Write \(\ell\) for the least center distance.
We claim that
\[
                         \ell^2\le 4(N-1).
\]
Pass to a minimal subfamily with this failure, of size \(m\ge2\).
In every real direction the projected centers have consecutive gaps
at most two. Indeed, a larger gap splits this subfamily into two
polynomially convex groups by minimality. The projection is the real
part of a complex linear functional of norm one. Its images of the
two groups, and hence their planar hulls, lie in strictly separated
half-planes. The separation lemma \cite[Lemma~1.1]{BF} would then
give polynomial convexity of the union.

Translate the centroid of the \(m\) centers to zero and choose a
farthest center \(c\), of norm \(r\). Project onto \(c/r\) and
order the projections \(r=t_1\ge\cdots\ge t_m\). This is the
one-dimensional argument of Goodman and Goodman
\cite[Lemma~1.2]{ABG}. Since the mean projection is zero,
\[
 r=\frac1m\sum_{j=1}^m(r-t_j)
 \le\frac1m\sum_{j=1}^m2(j-1)=m-1 .
\]
Now the center \(c'\) giving \(t_2\) has norm at most \(r\), so
\[
 \ell^2\le |c-c'|^2\le 2r(r-t_2)\le 4r\le 4(N-1).
\]
In particular the separation in Theorem~\ref{thm:explicit} alone
requires at least \(4098\) balls.

\heading{A collision in adjacent charts}
We first explain why dropping the merger step does not suffice.
Keep \(\tau,d,L,B\) from \eqref{eq:fourier} and \(A_0,M\) from
\eqref{eq:scales}. For the unit-ball construction replace the
length scales by
\begin{equation}\label{eq:unitscales}
 \delta=2^{-1024},\qquad s=2^{-1536},\qquad R=8\tau s=2^{-1559}.
\end{equation}
Rebuild \(W,a_w,e_w,P_w,\chi_w\) as in
Section~\ref{sec:perturb} with this \(\delta\). We work at radius
\(R\) until the final dilation by \(1/R\).

Consider \(w=(1,0)\) and \(v=(1,\delta)\) in complex coordinates.
Both lie in \(W\). In the unshifted list \eqref{eq:center}, take
the zero triple at \(w\) and take
\[
 (k,\ell,j)=(-\delta/s,0,\delta/(sL))
\]
at \(v\). These are integers since \(L\) divides \(\delta/s\).
The sheared height is zero and \(|sq|=\delta\) at \(v\).
The two centers are
\[
 (1,0),\qquad
 \frac{\bigl(\sqrt{1-\delta^2}+\delta^2,\,
             \delta(\sqrt{1-\delta^2}-1)\bigr)}
      {\sqrt{1+\delta^2}} .
\]
Write \((x,y)\) for the second center. It has norm one,
\(x>0\) and \(0<|y|\le\delta^3\). The squared distance is
\(2(1-x)\le2|y|^2\le2\delta^6<4R^2\). These two distinct balls
intersect even after repeated centers have been removed.
The same calculation holds at the scales of \eqref{eq:scales},
where \(\delta/s=2^{544}\) and \(\delta^3/R=2^{-393}\).

Why change both length scales? The projections of two nearby
charts differ by \(O(\delta)\) in operator norm. Across a set of
diameter \(O(\delta)\) their difference therefore varies by only
\(O(\delta^2)\). At the scales of \eqref{eq:scales},
\(\delta^2/s=2^{64}\). We now have
\begin{equation}\label{eq:tworatios}
 \frac{\delta^2}{s}=\frac{s}{\delta}=2^{-512}.
\end{equation}
The first ratio controls the error in units of the lattice spacing.
The second controls the derivatives of the cutoffs in the sum defining
the deformation.

\heading{Translated lattices}
For \(u,z\in\C^2\) put
\[
 [u,z]=u_1z_2-u_2z_1,\qquad e(u)=(-\overline{u_2},\overline{u_1}).
\]
This complex bilinear determinant satisfies \(|[u,z]|\le |u||z|\).
Identify the first two real coordinates of \(P_w z\) with one
complex coordinate. Then
\[
 \ip{z}{e_w}+i\ip{z}{Je_w}=[a_w,z],\qquad
 P_w^*(u_H,t)=u_H e_w+tJa_w .
\]
Choose a horizontal phase \(\theta_w\in[0,1)+i[0,1)\) for each
chart, as specified in Section~\ref{sec:phases}. Put
\(\vartheta_w=(\Re\theta_w,\Im\theta_w,0)\).
The points of \(Q+\vartheta_w\) have the form
\begin{equation}\label{eq:shifted}
 q=(q_H,q_t),\qquad q_H=k+i\ell+\theta_w,\qquad
 q_t=j+k/L,\qquad k,\ell,j\in\Z .
\end{equation}
The representative of \(\theta_w\) is fixed before we attach the
height \(j+k/L\). Retain every index with \(|sq|\le7\delta\), and set
\begin{equation}\label{eq:unitlift}
 b=b_{w,q}=P_w^*(sq)+\sqrt{1-|sq|^2}\,a_w .
\end{equation}
The list is finite. Indeed, writing \(w=\delta m\),
\(Z=1/\delta\) and \(P=\delta/s\), we have
\[
 |m_h|\le Z+2,\quad |k|,|\ell|\le7P+1,\quad
 |j|\le7P+(7P+1)/L.
\]
The zero triple is retained in every chart, since
\(s|\theta_w|<2s<7\delta\).

Each lift has norm one and \(P_w b=sq\). Within a chart the
translation cancels in differences, so distinct triples give
centers at least \(s\) apart. As in \eqref{eq:near},
\begin{equation}\label{eq:unitnear}
 |b-a_w|\le8\delta,\qquad |b-w|\le10\delta,\qquad
 |[w,b]-sq_H|\le14\delta^2 .
\end{equation}
The last bound follows from \([w,b]=|w|sq_H\) and
\(\bigl||w|-1\bigr|\le2\delta\).

\section{Separating the lifted centers}\label{sec:phases}

The two horizontal coordinates of a lift give a convenient way to
compare it with lifts in neighboring charts. In one block of charts
we express all horizontal coordinates relative to a common anchor.
The phases will cancel the chart-dependent translations to that
anchor. Between two blocks there is then just one translation to
avoid, irrespective of how many charts and heights occur.

\heading{One phase per chart}
Write \(m=32p+r\) coordinatewise, with \(p\in\Z^4\) and
\(0\le r_h<32\), also for negative entries of \(m\).
Use the anchor \(X_p=32\delta p\) and put
\[
 H=32^2=1024,\qquad T=16,\qquad
 \lambda(r)=\frac{r_1+32r_2+i(r_3+32r_4)}{H}.
\]
The two pairs of base-\(32\) digits give each class of
\(H^{-1}\Z[i]/\Z[i]\) exactly once. We choose one offset
\(\beta_p\) per block from the grid
\[
 \mathcal G=\{(u+iv)/(HT):u,v\in\Z,\ 0\le u,v<T\}.
\]
For \(w=\delta m\) define
\begin{equation}\label{eq:phase}
 \theta_w=\bigl([w,X_p]/s+\lambda(r)+\beta_p\bigr)\bmod\Z[i] .
\end{equation}
Reduce both coordinates into \([0,1)\). Here and below we use
the real coordinate order of Section~\ref{sec:unit} to read a
four-vector as a complex two-vector.

\heading{Choosing the offsets}
Two distinct blocks are neighbors if their indices differ by at
most one in each coordinate. Color each \(p\) by its four parities
in lexicographic order. Neighbors have distinct colors. We assign
offsets in increasing color order, including for blocks containing
no chart of \(W\). For each earlier neighbor \(p'\) of \(p\),
forbid the grid point nearest to
\[
 \beta_{p'}+[X_p,X_{p'}]/s\quad\text{modulo }H^{-1}\Z[i].
\]
Specifically, multiply the two coordinates by \(HT\), round each
by \(x\mapsto\lfloor x+1/2\rfloor\) and reduce modulo \(T\).
Use the lexicographically first pair \((u,v)\) still available.
There are at most \(3^4-1=80\) forbidden pairs among \(T^2=256\).

For \(z\in\C\) write \(\|z\|_H=\dist(z,H^{-1}\Z[i])\).
Any grid point at distance strictly less than \(1/(2HT)\) from
the target on this torus would be the unique nearest point.
Hence for every neighboring pair,
\begin{equation}\label{eq:offset}
 \|\beta_p-\beta_{p'}-[X_p,X_{p'}]/s\|_H\ge\frac1{2HT}.
\end{equation}
Equality is allowed at a tie. Reversing the order negates the
difference by antisymmetry, so the bound holds in both orders.

Induction over the sixteen colors defines every offset. No two
blocks of the same color impose conditions on one another. To evaluate
one of them, one follows at most fifteen successive steps to earlier
neighbors. At the scales of \eqref{eq:unitscales}, \(P=2^{512}\)
and
\[
 [X_p,X_{p'}]/s=H[p,p']/P,\qquad [w,X_p]/s=[m,32p]/P .
\]
Since \(HT\) divides \(P\), all phase coordinates are multiples
of \(1/P\). Both the offset rule and the index tests use only
rational arithmetic.

\Needspace{7\baselineskip}
\begin{lemma}[Separation]\label{lem:spacing}
At the scales of \eqref{eq:unitscales}, any two different retained
indices give lifts at distance greater than \(192R\).
\end{lemma}

\begin{proof}
Let \(b,b'\) be lifts in charts \(w,v\). In one chart the lower
bound \(s\) suffices. For \(|w-v|>21\delta\),
\eqref{eq:unitnear} gives \(|b-b'|>\delta\).
We compare all remaining pairs, with \(0<|w-v|\le21\delta\).

Their blocks either agree or are neighbors. Indeed, a difference of
two or more in any block coordinate costs at least \(33\delta\)
in that chart coordinate. Put \(X=X_p,\ Y=X_{p'}\) for the
respective anchors. Since each of the four remainders is at most
\(31\), we have
\[
 |w-X|\le62\delta,\quad |b-X|\le72\delta,\quad
 |X|\le1+64\delta,\quad |X-Y|\le64\delta ,
\]
with the analogous bounds at \(v\). To see the effect of the plus
sign in \eqref{eq:phase}, put
\[
 D_w=sq_H-[w,X],\qquad D_v=sq'_H-[v,Y].
\]
Bilinearity and \eqref{eq:unitnear} give
\[
 \begin{aligned}
 D_w-[X,b]&=sq_H-[w,b]+[w-X,b-X],\\
 |D_w-[X,b]|&\le(14+62\cdot72)\delta^2 .
 \end{aligned}
\]
The same calculation applies at \(v\). The remaining translation
between anchors is isolated by the identity
\[
 [X,b]-[Y,b']-[X,Y]=[X,b-b']+[X-Y,b'-Y].
\]
Together these estimates yield
\begin{equation}\label{eq:drift}
 \begin{aligned}
 |D_w-D_v-[X,Y]|&\le(1+64\delta)|b-b'|+C\delta^2,\\
 C&=2(14+62\cdot72)+64\cdot72=13564 .
 \end{aligned}
\end{equation}

Within one block, \(X=Y\) and the chart remainders differ.
By \eqref{eq:phase}, \((D_w-D_v)/s\) equals
\(\lambda(r)-\lambda(r')\) modulo \(\Z[i]\). Its modulus is
at least \(1/H\). For two different blocks we have
\[
 (D_w-D_v-[X,Y])/s
 \in \beta_p-\beta_{p'}-[X,Y]/s+H^{-1}\Z[i] .
\]
By \eqref{eq:offset} the modulus is at least \(1/(2HT)\).
In both cases \eqref{eq:drift} now gives
\begin{equation}\label{eq:spacing}
 \frac{|b-b'|}{s}\ge
 \frac{1/(2HT)-C\delta^2/s}{1+64\delta}
 >\frac{192R}{s}.
\end{equation}
Indeed \(1/(2HT)=2^{-15}\), \(C\delta^2/s<2^{-498}\)
and \(192R/s=3\cdot2^{-17}\). The estimate holds simultaneously
for all retained heights \(j,j'\).
\end{proof}

\Needspace{9\baselineskip}
\section{From translated patches to unit balls}\label{sec:unitcover}

In each chart translate the entire potential \(\Phi\) by
\(\vartheta_w\). The last factor of \(F\) in \eqref{eq:shear}
becomes \(g(t-(x-\Re\theta_w)/L)\). The horizontal mean of \(F\)
is still one at each height, all derivative bounds persist, and
the exceptional lattice is \(Q+\vartheta_w\). Put
\begin{equation}\label{eq:shiftedsum}
 \begin{aligned}
 u_w(z)&=P_wz/s-\vartheta_w,\qquad
 h_\theta(z)=A_0s^2\sum_{w\in W}\chi_w(z)\Phi(u_w(z)),\\
 \rho_\theta(z)&=|z|^2-1-h_\theta(z),\qquad
 \Omega_\theta=\{\rho_\theta\le0\},\\
 \Sigma_\theta&=\{z:\rho_\theta(z)=0,\ \dist(u_w(z),Q)\le3\tau
                           \text{ for some active }w\}.
 \end{aligned}
\end{equation}
Here active again means \(\chi_w(z)>0\).

\begin{lemma}\label{lem:translated}
If \(E\subset\C^2\) is compact and contains \(\Sigma_\theta\), then
\(\ball_2(0,\half)\subset\Omega_\theta\subset\widehat E\).
For each \(z\in\Sigma_\theta\) some retained lift
\eqref{eq:unitlift} satisfies \(|z-b_{w,q}|<R/2\).
\end{lemma}

\begin{proof}
We check the estimates of Proposition~\ref{prop:boundary} with
the changed parameters. Write \(U=A_0MB=2^{474}\). Since each
phase is constant in \(z\), the product rule gives
\[
 \begin{aligned}
 |h_\theta|&\le Us^2\le\tau s,\qquad
 |Dh_\theta|\le U(s+2s^2/\delta)\le\delta,\\
 D^2h_\theta&=A_0\sum_w\chi_w P_w^*D^2\Phi(u_w)P_w+E_\theta,\\
 \|E_\theta\|&\le U(4s/\delta+2s^2/\delta^2)<1 .
 \end{aligned}
\]
In the last line the two mixed terms each cost at most
\(2Us/\delta\), and \(Us/\delta=2^{-38}\). Hence
\(\Omega_\theta\) is compact and contains the closed half-ball in
its interior. On the zero level we have
\(\bigl||z|^2-1\bigr|\le\tau s\) and
\(|\nabla\rho_\theta|\ge2-3\delta>0\). This level is the boundary.
The unit normal \(\nu\) satisfies \(|\nu-z|\le2\delta\) as before.
For each active chart, \(|z-a_w|\le6\delta\) and
\(|\nu-a_w|\le8\delta\).

Off \(\Sigma_\theta\) on this boundary, each active chart contributes
a horizontal trace of at least \(1/2\) in its own frame by
\eqref{eq:positive}. The change to the true tangent costs at most
\(32\delta B=2^{-571}\). The remaining lower bound is positive,
so \eqref{eq:sum} and the trace comparison in \eqref{eq:trace} give
\begin{equation}\label{eq:unittrace}
 \tang{\nu}D^2\rho_\theta
 \le 4-27(\half-32\delta B)+2<-7 .
\end{equation}
Lemma~\ref{lem:max} proves the hull assertion.

For \(z\in\Sigma_\theta\), choose an active \(w\) and a point
\(q\in Q+\vartheta_w\) with \(|P_wz-sq|\le3\tau s\). Since
\(|P_wz|\le6\delta\), we have \(|sq|\le6\delta+3\tau s\le7\delta\).
For \(\alpha=\ip{z}{a_w}\) and \(\gamma=\sqrt{1-|sq|^2}\),
\(\alpha+\gamma\ge2-6\delta-49\delta^2>1\).
Subtracting squared norms as in Lemma~\ref{lem:cover} gives
\[
 |\alpha-\gamma|\le\tau s+(6\delta+7\delta)3\tau s
       =(1+39\delta)\tau s<2\tau s .
\]
The two errors are orthogonal, so
\[
 |z-b_{w,q}|^2=|P_wz-sq|^2+|\alpha-\gamma|^2
      <13(\tau s)^2<(R/2)^2 .\qedhere
\]
\end{proof}

\heading{Room to move the centers}
Write \(b_i\) for the retained lifts. For any \(b_i'\in\C^2\) with
\(|b_i'-b_i|\le R/4\), set \(c_i=b_i'/R\). Then
\(R K_n(c)\) is the union of the balls of radius \(R\) centered
at \((b_i',0)\). By Lemma~\ref{lem:spacing},
\[
 |c_i-c_j|>192-\half>128 \qquad (i\ne j).
\]
Fix \(|y|\le R/2\) in the remaining \(n-2\) coordinates. By
Lemma~\ref{lem:translated}, for each \(z\in\Sigma_\theta\) some
index \(i\) satisfies
\begin{equation}\label{eq:sliceroom}
 |(z,y)-(b_i',0)|^2
 < (R/2+R/4)^2+(R/2)^2
 =\tfrac{13}{16}R^2<R^2 .
\end{equation}
Thus the compact slice \(E_y=\{z:(z,y)\in R K_n(c)\}\) contains
\(\Sigma_\theta\). Apply Lemma~\ref{lem:translated} to \(E_y\)
and the polynomial \(p(\,\cdot\,,y)\) for any polynomial \(p\)
on \(\C^n\). For \(|x|\le1/2\) we obtain
\[
 |p(x,y)|\le\max_{z\in E_y}|p(z,y)|\le\max_{R K_n(c)}|p| .
\]
In dimension two we simply use \(E=R K_2(c)\).
All points of \(R K_n(c)\) have norm at least \(1-5R/4\).
The product just placed in the hull has norm at most
\(1/2+R/2<1-5R/4\). Dilation, as in
Corollary~\ref{cor:dilation}, therefore gives
\begin{equation}\label{eq:generalproduct}
 \ball_2(0,1/(2R))\times\ball_{n-2}(0,\half)
 \subset\widehat{K_n(c)}\setminus K_n(c).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:explicit}]
For \(b_i'=b_i\) all centers have norm \(1/R=2^{1559}\). The list
is nonempty, so its union of unit balls has distance \(1/R-1\)
from the origin. Equation~\eqref{eq:generalproduct} gives
\eqref{eq:unitproduct}.

For the second list we approximate the lift by a rational vector
before rounding. Define
\begin{equation}\label{eq:rational}
 b^0=\frac{3-|w|^2}{2}\,w+s\,q_H e(w)+s\,q_t Jw .
\end{equation}
With \(r_0=|w|\), the identity
\[
 1-r_0(3-r_0^2)/2=(r_0-1)^2(r_0+2)/2\le8\delta^2
\]
bounds the error in the radial normalization. The square root
in \eqref{eq:unitlift} differs from one by at most \(49\delta^2\).
The tangential part of \eqref{eq:rational} is \(r_0P_w^*(sq)\),
so its error is at most \(14\delta^2\). It follows that
\[
 |b^0-b|\le71\delta^2<R/8 .
\]
For the four real coordinates put
\begin{equation}\label{eq:eighths}
 (c_i)_h=\tfrac18\left\lfloor 8(b^0)_h/R+1/2\right\rfloor,
             \qquad 1\le h\le4 .
\end{equation}
The error in each coordinate of \(b^0/R\) is at most \(1/16\),
hence the Euclidean error is at most \(1/8\). Thus \(b_i'=Rc_i\)
satisfies \(|b_i'-b_i|<R/4\). In particular
\(\bigl||c_i|-1/R\bigr|<1/4\), and the same separation and product
inclusion follow. This recipe uses no square roots.
\end{proof}

\heading{The two charts revisited}
The colliding pair in Section~\ref{sec:unit} has chart indices
\((Z,0,0,0)\) and \((Z,0,1,0)\). Their common block has the
first color and offset zero. Its anchor is \((1,0)\). The two
determinant terms in \eqref{eq:phase} are \(0\) and \(-P\), so
the phases are \(0\) and \(i/H\). With the same integer triples,
the second vector in \eqref{eq:rational} becomes
\[
 b^0=(1+\delta^2/2-i\delta s/H,\ -\delta^3/2+i s/H).
\]
The quantities \(\delta^2/2,\delta s/H,\delta^3/2\) are all
less than \(R/16\), while \(s/(HR)=8192\). The two centers
in \eqref{eq:eighths} are exactly \((2^{1559},0)\) and
\((2^{1559},8192i)\).

\clearpage
\begin{proof}[Proof of Theorem~\ref{thm:separated}]
We choose the parameters in order. Keep \(H,T,A_0,M\) fixed and
put \(\Lambda_0=\max\{\Lambda,2\}\). Choose a positive dyadic
\(\tau\le2^{-26}\) so small that
\[
 8\tau(\Lambda_0+1)<\frac1{4HT}.
\]
Next choose a positive integer \(d\) so large that
\((2d+1)^3(1-4\tau^2)^d<1/2\). This is possible by exponential
decay. Set \(L=2d\), take \(B>(2d+1)^3L^2(4d)^2\), and put
\(U=A_0MB\). The proof of Lemma~\ref{lem:periodic} gives
\eqref{eq:multipliers} and \eqref{eq:positive} with the chosen
decay bound in place of the estimate using \(d=1024m\).

Finally take \(\delta=2^{-2a}\), \(s=2^{-3a}\), \(R=8\tau s\)
for a sufficiently large integer \(a\). Then
\(\delta^2/s=s/\delta=\sqrt{\delta}\) and \(P=2^a\) is divisible
by \(HT\) for \(a\ge14\). The phase rule and the cap test still
apply. The comparison before the last inequality in
\eqref{eq:spacing} gives for nearby distinct charts
\[
 \frac{|b-b'|}{s}\ge
 \frac{1/(2HT)-C\sqrt\delta}{1+64\delta}
 >\frac1{4HT}>8\tau(\Lambda_0+1)
\]
once \(a\) is large enough. The lower bounds \(s\) within one
chart and \(\delta\) for distant charts suffice as well.

At the same time \(Us/\tau\), \(U\sqrt\delta\) and \(\delta B\)
tend to zero. In particular we may impose
\[
 \begin{gathered}
 Us\le\tau,\qquad U\sqrt\delta(1+2\sqrt\delta)\le1,\qquad
 U(4\sqrt\delta+2\delta)<1,\\
 32\delta B<1/54,\qquad 71\sqrt\delta<\tau .
 \end{gathered}
\]
The first four bounds give the height, gradient, Hessian and
trace estimates of Lemma~\ref{lem:translated}, including
\eqref{eq:unittrace}. The last gives \(71\delta^2<R/8\).
For large \(a\) the cap and lift inequalities also hold, as does
the strict exclusion \(1/2+R/2<1-5R/4\).

Fix one such \(a\). The spherical centers have mutual distances
greater than \(\Lambda_0+1\). The rounding construction moves each
by less than \(1/4\) after dilation, so the distances still exceed
\(\Lambda_0\). For either list \eqref{eq:generalproduct} contains
the closed half-ball in every dimension. This proves the assertion
with one finite list for each choice of centers and each \(\Lambda\).
\end{proof}

\clearpage
\section{Filling a concentric ball}\label{sec:filling}

The slab bound in Section~\ref{sec:unit} comes from keeping the
centers in one two-plane. Allowing the planes to vary gives the
following consequence of the construction.

\heading{Spherical centers in the full space}
\emph{Fix \(n\ge2\), \(\Lambda\ge2\) and \(0<\varepsilon<1\).
For every sufficiently large \(D\) there is a finite union \(K\)
of closed unit balls in \(\C^n\) whose centers have norm \(D\)
and mutual distances greater than \(\Lambda\), such that}
\[
 \ball_n(0,D+1-\varepsilon)\subset\widehat K
                  \subset\ball_n(0,D+1).
\]
\emph{In particular \(\{z:|z|<D-1\}\subset\widehat K\setminus K\).}

The outer inclusion follows by testing complex linear functionals.
In fact, if \(D>\Lambda/2\), any concentric ball in the hull has
radius at most
\[
                       D+1-\frac{\Lambda^2}{8D}.
\]
Choose a unit vector \(u\) so that \(Du\) is at distance
\(\Lambda/2\) from one center. It is at least that far from
every center \(c\), so
\[
 \ip{u}{c}=D-\frac{|Du-c|^2}{2D}
          \le D-\frac{\Lambda^2}{8D}.
\]
The real projection onto \(u\) increases by at most one on each
ball and has the same maximum on \(K\) and its hull. For the latter
fact apply the hull inequality to the Taylor polynomials of
\(\exp f\), where \(f\) is complex linear with
\(\Re f(z)=\ip{u}{z}\), and pass to the limit. Thus the loss
in radius can tend to zero but cannot vanish at finite \(D\).

It suffices first to obtain \(\ball_n(0,D-1)\subset\widehat K\)
for every fixed separation threshold and all large \(D\). The
idea is to use a net in the last \(n-2\) coordinates. Near the
edge of the net the first two coordinates range over much smaller
balls. We keep the lattice spacing fixed in physical units, so
that slices whose centers could conflict have comparable charts.
Only boundedly many phase choices will be excluded in each chart.

\heading{The slices}
Take a maximal \(1/4\)-separated set \(Y\) in
\(\ball_{n-2}(0,D-1)\), with \(Y=\{0\}\) for \(n=2\).
It is finite, covers this ball within \(1/4\), and at most
\((1+8\Lambda)^{2n-4}\) of its points lie within \(\Lambda\) of
any given point, by packing balls of radius \(1/8\). Put
\[
 A_y=(D^2-|y|^2)^{1/2}\ge\sqrt{2D-1}.
\]
In the slice at \(y\) we use centers \((A_y b,y)\) with
\(|b|=1\). Choose an integer
\(h>63^4(1+8\Lambda)^{2n-4}\), then a constant \(S>4h\Lambda\)
so large that \(\tau=1/(8S)\le 2^{-26}\).
Choose \(d,L,B,U\) as in the proof of Theorem~\ref{thm:separated}
and set
\[
                  s_y=S/A_y,\qquad \delta_y=s_y^{2/3}.
\]
In the normalized slice use the charts \(W_y\) of
Section~\ref{sec:perturb} at scale \(\delta_y\) and the translated
lifts \eqref{eq:shifted}--\eqref{eq:unitlift} at spacing \(s_y\).
Use phases in \(\{j/h:j=0,\ldots,h-1\}\).

For \emph{any} such phases the resulting sublevel set \(\Omega_y\)
contains \(\{|u|^2\le1-\tau s_y\}\), lies in the hull of every
compact cover of its exceptional set \(\Sigma_y\), and each point
of \(\Sigma_y\) lies within \(4\tau s_y\) of a retained lift.
Indeed, \(s_y\to0\) uniformly as \(D\to\infty\), and
\(\delta_y^2/s_y=s_y/\delta_y=s_y^{1/3}\).
Thus the estimates in the proof of Lemma~\ref{lem:translated}
apply uniformly with \(Us_y\le\tau\),
\(U(4s_y^{1/3}+2s_y^{2/3})<1\) and \(32\delta_yB<1/54\).
The gradient estimate follows from \(Us_y^{1/3}(1+2s_y^{1/3})<1\).
The first inclusion uses \(|h_\theta|\le\tau s_y\).
These estimates require neither the block rule nor dyadic scales.

\heading{One forbidden phase per earlier chart}
Order the pairs \((y,w)\), \(w\in W_y\), arbitrarily. Distinct
lifts in one pair are already separated by at least \(S\) after
rescaling. Suppose a prospective center \((A b,y)\), \(A=A_y\),
lies within \(\Lambda\) of an earlier center \((A'b',y')\), \(A'=A_{y'}\),
from \((y',v)\). Necessarily
\[
 |y-y'|\le\Lambda,\qquad |A-A'|\le\Lambda,\qquad
 |b-b'|\le 2\Lambda/A .
\]
The last two inequalities follow from the reverse triangle inequality
and \(A|b-b'|\le |A b-A'b'|+|A-A'|\). Since \(A,A'\ge\sqrt{2D-1}\),
we have \(1/2\le\delta_y/\delta_{y'}=(A'/A)^{2/3}\le2\) for large \(D\).
By \eqref{eq:unitnear},
\[
 |w-v|\le10\delta_y+2\Lambda/A+10\delta_{y'}
              \le 31\delta_{y'} .
\]
The last bound uses \(2\Lambda/A\le\delta_{y'}\). For each
\(y'\) this leaves at most \(63^4\) choices of \(v\). In
particular, fewer than \(h\) earlier pairs need be considered.

Write \(\theta,\theta'\) for the two phases. The first real
horizontal coordinates satisfy
\[
 \ip{A b}{e_w}=S(k+\theta),\qquad
 \ip{A'b'}{e_v}=S(k'+\theta').
\]
Since \(|e_w-e_v|=|a_w-a_v|\le 37\delta_{y'}\), subtraction gives
\[
 \dist\left(\theta-\theta'-
       \frac{A}{S}\ip{a_w}{e_w-e_v},\Z\right)
 \le\frac{\Lambda+8\cdot37 A\delta_y\delta_{y'}}{S}
 <\frac1{2h}.
\]
Indeed the two error terms come from \(A b-A'b'\) and
\(A(b-a_w)\), respectively, and
\(A\delta_y\delta_{y'}/S\le2s_y^{1/3}\to0\) uniformly.
The center of this forbidden arc is independent of both lattice
indices. Its length is less than \(1/h\), so each earlier pair
excludes at most one choice. Choosing a remaining phase at each
step separates all centers.

\heading{Passing to the hull}
Let \(K\) be the union of the closed unit balls at these centers.
Suppose \(|z|^2+|\eta|^2\le(D-1)^2\) and choose \(y\in Y\) with
\(|\eta-y|\le1/4\). Then
\[
 A_y^2-|z|^2\ge 2D-1-(D-1)/2>A_y/8
                    =\tau s_y A_y^2 .
\]
Hence \(z/A_y\in\Omega_y\). For every \(u\in\Sigma_y\) there
is a retained lift \(b\) with
\[
 |(A_yu,\eta)-(A_yb,y)|\le 4A_y\tau s_y+1/4=3/4 .
\]
Thus the compact set \(\{u:(A_yu,\eta)\in K\}\) covers
\(\Sigma_y\). Applying the slice hull inclusion to
\(u\mapsto p(A_yu,\eta)\) proves \((z,\eta)\in\widehat K\).

Finally set \(r=\varepsilon/2\). Apply the result just proved at
radius \(D/r\) with separation threshold \(\Lambda/r\), and
dilate by \(r\). The resulting union \(K_r\) of radius-\(r\)
balls has centers of norm \(D\), and its hull contains
\(\ball_n(0,D-r)\). Enlarge the balls to radius one to obtain
\(K\). For \(|v|\le1-r\), \(K_r+v\subset K\), so translation
invariance gives \(\widehat{K_r}+v\subset\widehat K\).
The union of these translates contains
\(\ball_n(0,D+1-2r)\), as claimed.

\heading{Iteration}
We return to the Cantor sets of Section~\ref{sec:intro}.
J\"oricke \cite{JD} obtained Cantor sets of Hausdorff dimension
one whose polynomial hulls have interior. Here we impose a different
geometric condition. For any \(0<b<1\) we can take a self-similar
Cantor set \(E\subset\ball_n(0,1)\) with
\[
               \ball_n(0,b)\subset\widehat E\setminus E
\]
using homotheties of a single ratio whose images of the closed unit
ball are pairwise disjoint.

Indeed, increasing \(b\) if necessary, assume \(b\ge1/2\).
Take the preceding unit balls with center distances greater than
four and \(D\) so large that \((D-2)/(D+2)>b\). Write
\(B_t=\ball_n(0,t)\) and put
\[
 f_i(z)=\frac{c_i+2z}{D+2},\qquad F(X)=\bigcup_i f_i(X).
\]
The balls \(f_i(B_1)\) are disjoint and lie in \(B_1\setminus B_b\).
Since \(2b\ge1\), \(F(B_b)\) contains the original unit balls
scaled by \(1/(D+2)\). Thus \(\widehat{F(B_b)}\) contains
\(B_{(D-1)/(D+2)}\), hence \(B_b\).

For compact \(X\), affine invariance gives
\(F(\widehat X)\subset\widehat{F(X)}\). Thus \(B_b\subset\widehat X\) implies
\[
 B_b\subset\widehat{F(B_b)}
       \subset\widehat{F(\widehat X)}
       \subset\widehat{F(X)}
\]
by idempotence. Starting with \(X=B_1\), we obtain
\(B_b\subset\widehat{F^k(B_1)}\) for every \(k\).
The decreasing intersection \(E=\bigcap_k F^k(B_1)\) is a Cantor
set. Indeed, nested balls code the infinite words on the centers
bijectively, with diameters tending uniformly to zero. There are
at least two centers since a single ball missing the origin is
polynomially convex.
This coding also gives \(F(E)=E\). For each polynomial the maxima
of its modulus on the decreasing compact sets tend to the maximum
on \(E\), as is seen by taking a convergent subsequence of
maximizers. This proves the inclusion.

\clearpage
\section{Formalization and exact arithmetic}\label{sec:formal}

The L124 archive gives end-to-end Lean~4 proofs of all twelve numbered
results under their stated hypotheses. Three further consequences have
analytic proofs only. They are the quadratic ball-count bound in
Section~\ref{sec:unit} and, in Section~\ref{sec:filling}, the filling of a
full-dimensional concentric ball and the self-similar Cantor set
construction. Neither Python program checks these three arguments.

In the formal definition, \(z\) belongs
to \(\widehat K\) if for each complex multivariate polynomial \(p\)
there is a point \(w\in K\) with \(|p(z)|\le |p(w)|\). For nonempty
compact \(K\), the library proves that this agrees with the definition
in Section~\ref{sec:intro}.

\heading{The boundary and the disjoint cover}
Lemmas~\ref{lem:max} and~\ref{lem:periodic} give the boundary maximum
test and the periodic potential. The formal proof differentiates
the full sum of localized potentials, including at the edges of the
cutoffs. It proves the trace estimate and hull inclusion of
Proposition~\ref{prop:boundary} and the covering estimate of
Lemma~\ref{lem:cover}. The bound in Lemma~\ref{lem:merge} holds
for every order of legal mergers. Proposition~\ref{prop:slices} and
Corollary~\ref{cor:dilation} use the same family, obtained by the
lexicographic rule, before and after dilation.

\heading{Unit balls}
In Theorem~\ref{thm:separated} the formal proof chooses the spherical
and eighth-grid lists in \(\C^2\) before quantifying over the ambient
dimension. In Theorem~\ref{thm:explicit} the two lists have the same
prescribed index set. The library constructs the phases, proves
separation for every pair of distinct retained indices
(Lemma~\ref{lem:spacing}) and controls the displacement under rounding.
It also proves the global covering result for the translated potential
(Lemma~\ref{lem:translated}). For the hull inclusions in
Proposition~\ref{prop:slices} and Theorems~\ref{thm:separated}
and~\ref{thm:explicit}, the formal proofs use a shorter argument
that transfers a maximum to a local graph in a single chart.

The formal proof of Theorem~\ref{thm:main} specializes
\texttt{Kallin.congruent\_counterexample}. This result also exhibits
a closed analytic disk lying entirely in \(\widehat K\setminus K\),
including its boundary circle. For a fixed number of balls,
\texttt{Kallin.fixed\_count} proves polynomial convexity for \(N\)
unit balls when all center distances exceed \(2(N-1)\). This linear
criterion gives at least \(66\) balls per list in Theorem~\ref{thm:explicit}.
The quadratic bound raises this to \(4098\).

\heading{Verification}
The archive records \(498\) theorems in \(60\) modules. After
module replay, \texttt{leanchecker} and \texttt{nanoda\_bin}
accepted the same export of \(39{,}415\) declarations including
dependencies. Its only axioms are \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

The scripts \texttt{verify.py} and \texttt{verify\_congruent.py} check
identities and bounds by exact arithmetic for the merger and unit-ball
constructions, respectively. The latter computes individual rational
centers and checks selected pairs, including the adjacent-chart example
in Section~\ref{sec:unit}, which lies outside the formal statements.
Neither enumerates the family or the Fourier sum. Lean uses neither script.

\Needspace{5\baselineskip}
\begingroup
\hyphenpenalty=10000
\heading{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed the manuscript, and take full responsibility for its content. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript preparation and editing.
\par\endgroup

\end{document}